\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PLnumber}{038}
\newcommand{\PLversion}{1.0.0}
\hypersetup{
  pdftitle={Four prescribed translates of a progression-free set},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={Equality and stability for small sumsets in arbitrary abelian groups},
  pdfkeywords={sumsets, prescribed translates, arithmetic progressions, unique sums, stability}}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\iso}{\cong}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\pt}{\mathord{\bullet}}
\newcommand{\blank}{\mathord{\cdot}}
\newcommand{\smallgrid}[9]{%
 \begin{array}{c|ccc}
   2 & #7 & #8 & #9\\
   1 & #4 & #5 & #6\\
   0 & #1 & #2 & #3\\ \hline
     & 0 & 1 & 2
 \end{array}}
\title{Four prescribed translates\\of a progression-free set}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $S$ and $T$ be finite subsets of an abelian group. In each set suppose
that $x+z=2y$ forces $x=y=z$, even when the endpoints coincide.
Put $n=|S|$ and $B=|S+T|$. For three or more shifts we have $B\ge 2n$.
For four shifts, equality holds exactly when no sum has a unique
representation. If $|T|=4$ and $S$ is nonempty, equality forces $T$ to be
a square in a coset of a subgroup of order nine and exponent three.
Within each occupied coset the points of $S$ form a cross in the same
directions. The occupied cosets satisfy the same progression condition
in the quotient. These conditions suffice. For four shifts, fewer than
$n/5$ unique sums force a square. Outside the square case we prove
$20B\ge 41n$ for four or more shifts, and $7B\ge 15n$ for five or more.
If $T$ is a square, remove in one round every $x\in S$ for which $x+T$
contains a unique sum. This leaves the greatest subset attaining equality. The number
deleted is at most the number of unique sums and at most $4(B-2n)$.
Both bounds are sharp.
\end{abstract}
\PLsubjects{sumsets, prescribed translates, arithmetic progressions, unique sums, stability}
{11B13, 11B25, 05D10}

\section{The four-shift problem}\label{sec:intro}
How small can the union of four translates of a set be when both the
set and the shifts avoid arithmetic progressions? Write the union as
$S+T=\{x+t:x\in S,\ t\in T\}$. Think of $x+T$ as the row indexed by
$x$. Each row has four entries. The multiplicity $\nu(s)$ counts
ordered pairs $(x,t)\in S\times T$ with $x+t=s$.
A sum is \emph{unique} if $\nu(s)=1$.

\begin{figure}[ht]
\centering
\[
\underbrace{\smallgrid{\blank}{\pt}{\pt}{\pt}{\blank}{\blank}{\pt}{\blank}{\blank}}_{C}
\qquad+\qquad
\underbrace{\smallgrid{\pt}{\pt}{\blank}{\pt}{\pt}{\blank}{\blank}{\blank}{\blank}}_{Q}
\qquad\longrightarrow\qquad
\underbrace{\smallgrid{2}{2}{2}{2}{2}{2}{2}{2}{0}}_{\text{representation counts}}
\]
\caption{Four rows and four shifts in $\F_3^2$. Add coordinates modulo three,
with the first coordinate horizontal. Bullets mark occupied points.}
\label{fig:plane}
\end{figure}

In Figure~\ref{fig:plane}, $(1,1)$ comes from $(1,0)+(0,1)$ and
$(0,1)+(1,0)$. Every sum that occurs has two representations.
The missing point $(2,2)$ would require a row with both coordinates
nonzero. We will see why this little array governs equality even when
the ambient group is infinite.

\subsection{Results}
Let $S,T$ be finite subsets of an abelian group $G$.
Call $A$ \emph{progression-free} if
\begin{equation}\label{eq:free}
  x,y,z\in A,\quad x+z=2y\quad\Longrightarrow\quad x=y=z .
\end{equation}
\textbf{Standing assumption.} Both $S$ and $T$ satisfy \eqref{eq:free}.
In particular $2x=2y$ forces $x=y$ in either set. Three points in
$\F_2^2$ contain no progression with three distinct terms, yet
adding that set to itself gives only four sums. Put
\[
 n=|S|,\qquad B=|S+T|,\qquad \Delta=B-2n .
\]

\begin{theorem}[Prescribed shifts]\label{thm:floor}
For $|T|\ge3$ we have $\Delta\ge0$. Two distinct sums can be chosen in
each row so that all $2n$ choices are different. If $|T|\ge5$, then
$n\le7\Delta$.
\end{theorem}

For nonzero $a,b$ satisfying $3a=3b=0$ and $a\ne\pm b$, write
\begin{equation}\label{eq:plane}
 H=\langle a,b\rangle\iso\F_3^2,\qquad
 Q=\{0,a,b,a+b\},\qquad C=\{a,-a,b,-b\}.
\end{equation}
We call $t+Q$ a \emph{square} and $z+C$ a \emph{cross} for these
directions. This is the configuration of Figure~\ref{fig:plane} in the basis
$a,b$.

\begin{theorem}[Four shifts]\label{thm:equal}
Let $|T|=4$. Then $\Delta=0$ if and only if there is no unique sum.
Every sum present in this case occurs exactly twice.
For $S\ne\varnothing$, equality holds if and only if all of the following
conditions hold for some $a,b$ as in \eqref{eq:plane}.
\begin{enumerate}
\item $T=t+Q$ for some $t\in G$.
\item In each coset of $H$ that meets $S$, the intersection is a single
cross $z+C$.
\item The set of these cosets satisfies \eqref{eq:free} in $G/H$.
\end{enumerate}
Conversely, start with any finite progression-free set in $G/H$ and
choose a centre $z$ independently in each of its cosets. The resulting
union of crosses is progression-free and gives equality for $t+Q$.
\end{theorem}

If $S$ is empty, equality and the absence of unique sums hold for
every four shifts satisfying our hypotheses. No square is forced.

\begin{theorem}[Stability and deletion]\label{thm:stable}
Suppose $|T|\ge4$. There is a greatest member $R$ under inclusion
among all subsets $U\subseteq S$ satisfying $|U+T|=2|U|$.
\begin{enumerate}
\item If $T$ is not a square as in \eqref{eq:plane}, then $R=\varnothing$
and $n\le20\Delta$, or equivalently $20B\ge41n$. For $|T|\ge5$,
\tref{thm:floor} gives the stronger $n\le7\Delta$.
\item If $T=t+Q$, then $R$ is the union of all crosses $z+C$ contained
in $S$, and $|S\setminus R|\le4\Delta$.
\end{enumerate}
Thus $20\Delta<n$ forces a square and a nonempty $R$. Even under this
strict inequality the coefficient four in the deletion bound cannot
be decreased.
\end{theorem}

Greatest means that \textit{every} equality subset lies in $R$. Thus a
choice of coordinates for the square cannot affect which rows survive.
The quotient condition in \tref{thm:equal} applies to the occupied cosets of
$R$. Example~\ref{ex:73} shows what can go wrong for $S$ itself.

For example, $24$ rows and $49$ sums give $\Delta=1$.
With at least four shifts this forces exactly four, forming a square.
At least $20$ rows survive as disjoint crosses with common directions.
The example in \sref{sec:deletion} shows why a twenty-first row
need not be recoverable.

\paragraph{Proof outline.}
With three shifts the incidence graph has at most one cycle per
component. Deleting shifts then controls the frequencies of sums
(\sref{sec:counts}). For four shifts there are two possibilities.
A repeated difference arranges the shifts in a parallelogram.
Parity on its unit squares determines the equality cases, and counting
changes in parity gives a gap in all other parallelograms
(\sref{sec:rect}). When all differences are distinct, a local counting
argument bounds how many rows can be supported by the few sums of odd
multiplicity (\sref{sec:charges}). In \sref{sec:deletion} this gives a first
bound $n\le24\Delta$ outside the square and a sharp deletion bound
on the square. Counting unique sums in \sref{sec:unique} lowers $24$
to $20$ and identifies the surviving rows in one round.

\section*{Related work}
\paragraph{Choosing shifts.}
Bollobás, Leader and Tiba~\cite[Theorem~1]{blt} show that for finite
sets $A,D$ of integers with $|A|\ge|D|\ge3$, three suitably chosen
elements of $D$ give at least $|A|+|D|-1$ sums with $A$. When
$|D|=3$, this gives $|A|+2$. An ordered argument in~\cite[Section~3]{ordered}
gives $|A+D|\ge |A|+|D|+1$ for finite progression-free $A\subseteq\Z$
with $|A|\ge5$ and any finite $D\subseteq\Z$ with $|D|\ge2$,
even when $D$ contains a progression. Here we impose \eqref{eq:free}
on both sets. Any prescribed triple then gives at least $2|A|$
sums in any abelian group. The author's work in preparation on
reflections shares the three-shift argument, which we give in full below.

Sanders~\cite[Theorem~1.4]{sanders} uses the convention
\eqref{eq:free} to study growth of the self-sum $S+S$.
Elsholtz, Ruzsa and Wurzinger~\cite{erw} restrict progressions
in the sumset. Here the summands satisfy \eqref{eq:free} even
when their sumset contains a whole line, as in Figure~\ref{fig:plane}.

\paragraph{The configuration of order nine.}
The array in Figure~\ref{fig:plane} is known. Let $y=-a-b$ be its missing
sum. Then $C$ and $y-Q$ partition $H\setminus\{0\}$, and each nonzero
element occurs exactly twice as a difference from the first part to
the second. These are the two blocks of the $(9,2,4,2)$ strong external
difference family in Huczynska and Paterson~\cite[Example~3.3, preprint]{hp}.
Huczynska, Jefferson and Nepšinská~\cite[Table~2]{hjn} list one
equivalence class in $\F_3^2$ and none in $\Z/9\Z$.
The pair $(C,Q-y)$ is also a two-fold near-factorization of $H$
in the terminology of Kreher, Li and Stinson~\cite{kls}.
\tref{thm:equal} forces this array and determines how its copies
fit together without prescribing the group, $|S|$ or the missing sums.

\paragraph{Unique sums and small sumsets.}
Leung and Schmidt~\cite[Theorem~7]{ls} obtain structural information
for pairs without a unique sum in a finite abelian group generated by
the two sets, each containing zero, under a group-size hypothesis.
Their threshold $|G|>12^{(|S|+|T|-2)/4}$ already excludes the case
of four rows and four shifts in a group of order nine.
Grynkiewicz's inverse theorem~\cite[Theorem~4.1]{gry} treats
$B=n+|T|$, which at four shifts and $B=2n$ means $n=4$. Two
crosses at distinct integer heights already have $n=8$ and $B=16$.

There is also a direct comparison with the popular-sums theorem of
Grynkiewicz and Wang~\cite[Theorem~1.8]{gw}. If every sum occurs twice and
$|T|=4$, the truncated sum $\sum_s\min(\nu(s),t)$ equals $4n$ for
$t=2,3,4$. Their strict upper thresholds at these values are
$2n+4,3n+2,4n-2$, respectively. None applies for $n\ge4$.
Here \eqref{eq:free} controls the distance
to equality while the shifts stay fixed.

\section{Three shifts and representation counts}\label{sec:counts}
\subsection{A sparse incidence graph}
For $T=\{a,b,c\}$ join each $x\in S$ to its three sums in $x+T$,
keeping row and sum vertices distinct. A sum in at least two
rows is \emph{shared}.

\begin{lemma}\label{lem:three}
For three shifts, $B\ge2n$. More precisely, $\Delta$ is the number of
tree components of the incidence graph. Every other component has
exactly one cycle.
\end{lemma}

\begin{proof}
First prove $B\ge2n$ by induction, starting with the empty set.
If a row has at most one shared sum, delete it. Restoring it restores
at least two sums, as required. Hence we may assume that every row
has at least two shared sums.

Write $u=b-a$, $v=c-b$ and $w=a-c$, so that $u+v+w=0$.
The six signed differences are distinct. Otherwise two different
ordered pairs with the same difference would have to share an
endpoint in opposite positions, violating \eqref{eq:free} for $T$. Two rows therefore share
at most one sum and meet precisely at one of these six displacements.
Opposite neighbours at any row violate \eqref{eq:free} for $S$.

\newpage
\emph{With at least two shared sums in every row, no sum occurs
three times.}
Suppose instead that $s$ occurs three times. The rows $s-b,s-a,s-c$ translate to
$0,u,-v$. Each needs a neighbour outside this triangle. In each
row the two internal displacements and their negatives leave just
the following possibilities.
\[
\begin{array}{c|ccc}
 \text{row}&0&u&-v\\ \hline
 \text{candidates}&w,-w&-w,u-v&u-v,w
\end{array}
\]
Among the three candidates every pair has a midpoint in the
triangle. The pairs $(w,-w)$, $(w,u-v)$ and $(-w,u-v)$ have
midpoints $0,-v,u$, respectively. The steps are nonzero, so at most
one candidate is present. None serves all three rows.

\emph{No row has three shared sums.}
Place such a row at $0$, and draw an arrow $i\to j$ between distinct
shifts if $i-j$ is a row. Each vertex now emits exactly one arrow, and there
are no opposite arrows. This gives a directed triangle, so we can
label the shifts to make $u,v,w$ rows.

At $u$ a second neighbour besides $0$ must be $u-v$ or $u-w$.
The other possibilities $2u,-w,-v$ are forbidden by reflection in
$u$ or $0$. Suppose $u-v$ occurs. To find its next neighbour, exclude
the following four possibilities using the indicated rows.
\[
\begin{array}{c|cccc}
 \text{forbidden row} & 2u-v & -v & u-2v & 2u\\ \hline
 \text{opposite endpoint} &v&v&u&0\\
 \text{midpoint} &u&0&u-v&u
\end{array}
\]
The only remaining neighbour besides $u$ is $-2v$. The choice $u-w$
similarly forces $-2w$. Thus we may suppose that $-2v$ is present.
Applying the argument at $v$ gives $-2w$ or $-2u$. But
$(-2v)+(-2w)=2u$ forces $-2v=u=-v-w$, hence $v=w$. The other
case similarly gives $v=u$. Both are impossible. This step needs
\eqref{eq:free} even when the two negative doubles coincide.

Every row now has one private and two shared sums, with exactly two
rows at each shared sum. This gives $n+2n/2=2n$ sums and completes
the induction.

A component with $r$ rows and $s$ sums has $s\ge2r$ by the bound
just proved on its row set. Of its $3r$ edges, a spanning tree uses
$r+s-1$, leaving $2r+1-s$ edges. Hence $s=2r+1$ for a tree and
$s=2r$ otherwise, with just one extra edge in the latter case.
Sum over components.
\end{proof}

In hypergraph terms the triples $x+T$ have nonpositive excess on
every subfamily, using the convention of Loh and Pagh
\cite[Definition~2.1]{loh}. Equality occurs, for instance, at
$S=T=\{0,1,3\}$ in $\Z/8\Z$, with sums $\{0,1,2,3,4,6\}$.

\begin{proof}[Proof of \tref{thm:floor}]
Fix three shifts and give each row two copies of its
list of sums. A collection of copies from $k$ rows has size at most
$2k$ and union of size at least $2k$. Hall's theorem~\cite{hall}
gives distinct representatives. More shifts can only increase the union.

\subsection{Deleting columns}\label{sec:columns}
For $i\ge1$ let $m_i$ count the sums occurring in exactly $i$ rows.
Call sums of multiplicity two and three double and triple sums,
respectively.
When $|T|=4$, the four possible deletions of one shift each lose at
most $\Delta$ sums by \lref{lem:three}, and between them they lose each
unique sum just once. Also $\sum_i i m_i=4n$ and $\sum_i m_i=B$.
It follows that
\begin{equation}\label{eq:mult}
 m_1=2\Delta+m_3+2m_4,\qquad
 2\Delta\le m_1\le4\Delta,\qquad
 m_3\le2\Delta,\qquad m_1+m_3\le6\Delta .
\end{equation}
In particular $m_1=0$ is equivalent to equality, in which case
$m_3=m_4=0$. This proves the unique-sum assertions in
\tref{thm:equal}, including the case $n=0$.

Now take exactly five shifts. For each of the ten pairs of deleted
shifts, the loss is again at most $\Delta$. A unique sum is lost four
times and a double sum once. Consequently
\[
 n+3\Delta=3B-5n=\sum_{i=1}^{5}(3-i)m_i
 \le 2m_1+m_2 \le 4m_1+m_2 \le 10\Delta .
\]
This gives $n\le7\Delta$. For more shifts use any five of them
and then restore the rest.
\end{proof}

\section{Parallelograms and parity}\label{sec:rect}
We now assume that $|T|=4$. If two distinct ordered pairs of
distinct shifts have the same difference, they have four different
entries. A common entry would give cancellation or a forbidden
progression. Thus after translation
\begin{equation}\label{eq:rect}
 T=\{0,a,b,a+b\}
\end{equation}
with $a,b$ nonzero and $a\ne\pm b$. Also $2a,2b\ne0$ by
\eqref{eq:free} for $T$. We first analyse this case.

\subsection{What parity forces}
\begin{lemma}\label{lem:grid}
Suppose \eqref{eq:rect} holds, $S\ne\varnothing$ and every sum occurs
twice. Then $3a=3b=0$ and each occupied coset of $\langle a,b\rangle$
meets $S$ in a cross.
\end{lemma}
\begin{proof}
Choose a row $x$ in one such coset. Write
\[
 f(i,j)=\ind_S(x+ia+jb),
\]
where both indices range over the cyclic groups of the orders of
$a,b$, respectively, using $\Z$ for an infinite order. This map from
the grid to the coset may initially have repetitions. Each unit square
has even total since its four values count the representations of its
upper right corner. Sum modulo two over a rectangle in the integer
lattice, before identifying cyclic indices. Every vertex other than a
corner occurs twice or four times. The four corners give
\[
 f(i,j)=r(i)+c(j)\pmod 2,\qquad
 r(i)=f(i,0),\quad c(j)=f(0,j)+f(0,0)\pmod 2 .
\]
Both binary sequences are nonconstant. Otherwise an occupied site
gives a full line in one direction, contrary to \eqref{eq:free}.

If a bit repeats in $r$ and the opposite bit repeats in $c$, their
four crossings are occupied. Write these points as
$z,z+p,z+q,z+p+q$, where $p,q$ are nonzero steps on the two axes.
The points $z-p,z-q$ are absent by \eqref{eq:free}. Even parity on
the opposite rectangle through $z$ forces $z-p-q$ to be present.
Now $p+q\ne0$, since $z+p$ is present and $z-q$ absent. The two
opposite corners $z\pm(p+q)$ contradict \eqref{eq:free} at $z$.

Each axis has at least three indices. Thus exactly one bit repeats
on each, the same bit on both axes. The other bit occurs once on
each. An axis with at least four indices would contain three
consecutive repeated bits. Crossing them with the exceptional bit
on the other axis gives three occupied points in progression.
Both orders must therefore be three. The vectors $a,b$ are independent
since $a\ne\pm b$. At the intersection of the exceptional indices
the entry is zero and its four axial neighbours are all the occupied
sites. The argument works in every occupied coset.
\end{proof}

\subsection{Putting the cosets together}
In \eqref{eq:plane}, both $C$ and $Q$ satisfy \eqref{eq:free}.
For $Q$ this follows coordinatewise. For $C$ the third point on the
line through two distinct arms is the origin or has both coordinates
nonzero. The array in Figure~\ref{fig:plane} proves $|C+Q|=8$. Distinct
cosets give disjoint outputs, so any union of whole crosses, one per
occupied coset, gives equality in the count.

There is one further condition for this union to be progression-free.
We have $C+C=H$ since opposite arms give zero, equal arms give the
four axial points, and perpendicular arms give the four remaining
points. Suppose the occupied cosets form a nonconstant progression
$X+Z=2Y$ in the quotient. Fix \emph{any} middle row $y$ in $Y$. Write
$z_X,z_Z$ for the two endpoint centres. Because $2y-z_X-z_Z\in H=C+C$, the double
$2y$ is the sum of two rows in the endpoint cosets. This works
also when $X=Z\ne Y$. In the other direction, progression-freeness
of the set of occupied cosets forces the three rows of any progression
into one coset, where the cross is progression-free. This proves
the classification and the construction in the parallelogram case.

\subsection{A gap away from order three}
\begin{lemma}\label{lem:rectgap}
If \eqref{eq:rect} holds and at least one of $3a,3b$ is nonzero,
then $n\le24\Delta$.
\end{lemma}
\begin{proof}
First suppose, interchanging axes if needed, that $ka\ne0$ for
$1\le k\le4$. Let $h(z)=1$ if exactly one of $z,z+b$ lies in $S$,
and $h(z)=0$ otherwise. Among the pairs $z,z+b$ with both entries
in $S$ no two share a point, by \eqref{eq:free} and $2b\ne0$.
Counting the $2n$ occupied incidences in all pairs gives
$|\operatorname{supp}h|\ge n$. Moreover,
\[
 \card{\{z:h(z)\ne h(z+a)\}}=m_1+m_3 .
\]
Indeed a change means precisely that $z+a+b$ has an odd number of
representations.

No nine consecutive sites on an $a$-line can all have $h=1$.
Colour them by which of the two points is occupied. A monochromatic
three-term progression of indices has common difference $k$ with
$1\le k\le4$, and so produces a forbidden progression of step $ka$.
On a cyclic line the endpoints can coincide, for instance at step
$3a$ in order six or $4a$ in order eight. Condition~\eqref{eq:free}
still forbids the progression.

For completeness, colour $1,\ldots,9$ red and blue with $5$ red and
suppose there is no monochromatic progression. If $4,6$ are blue
then $2,8$ are red, impossible. They cannot both be red. Reflect to
make $4$ blue and $6$ red. The pairs
$(5,6),(4,7),(1,5),(7,9),(5,8),(2,4)$ successively force
$7,1,9,8,2,3$ to be blue, red, blue, red, blue, red. Now $1,3,5$
are red.

Each run of ones has length at most eight and two boundary changes.
The support is finite, and no finite line is entirely ones. Hence
$n\le|\operatorname{supp}h|\le4(m_1+m_3)\le24\Delta$ by
\eqref{eq:mult}.

Otherwise both orders are three or four, one of them four. The
subgroup they generate has at most sixteen elements. On each
occupied coset the three-shift bound gives nonnegative integral
excess, and zero excess is impossible by \eqref{eq:mult} and
\lref{lem:grid}. As different cosets give disjoint sums, adding
the bounds on the cosets even gives $n\le16\Delta$.
\end{proof}

The short axes need separate treatment. In $\Z/4\times\Z/3$ take
$S=\{(0,0),(1,0),(2,1),(3,1)\}$ and $T=\{0,a,b,a+b\}$ for the
coordinate vectors $a,b$. Both sets satisfy \eqref{eq:free}, but
$h(j,0)=1$ for every $j$. This line has no boundary changes.

\section{Twelve distinct differences}\label{sec:charges}
\begin{lemma}\label{lem:distinct}
Suppose the twelve ordered differences of distinct shifts are all
different. Then
\begin{equation}\label{eq:charge}
 n\le5m_1+2m_3\le24\Delta .
\end{equation}
\end{lemma}

\begin{proof}[Proof of \lref{lem:distinct}]
We charge every row to a unique or triple sum, at most five rows
to each unique sum and two to each triple sum. Then \eqref{eq:mult}
gives the coefficient $5\cdot4+2\cdot2=24$.

\subsection{Which rows need to be assigned?}
At row $x$ put an arrow $i\to j$ on the four shifts when $i\ne j$
and $x+i-j\in S$. Thus $i$ emits $\nu(x+i)-1$ arrows. Opposite
arrows are impossible. Call a row \emph{full} if it has no unique
sum. Among full rows, call one a \emph{fork} if some shift receives
at least two arrows. Every other full row has exactly one arrow
entering and one leaving each shift, since the four positive
outdegrees sum to at most four. Call it a \emph{cycle row}. Its
arrows form a directed four-cycle because shorter cycles would
leave a loop or a pair of opposite arrows.

Each nonfull row chooses a unique sum to pay for itself. Each cycle
row will pass its cost to a nonfull neighbour or a fork. A fork
will charge its cost, including at most one cycle, to a unique or
triple sum. The final count bounds the total reaching each sum.

\subsection{Cycle rows}\label{sec:cycle}
In a cycle $i\to j\to k\to l\to i$ at $x$, take the nonadjacent
edges with displacements $u=i-j$ and $v=k-l$. We have $u+v\ne0$
since $i-j\ne l-k$. The other two edges have total displacement
$-u-v$. Choose the pair so that $x+u+v$ is absent, as
\eqref{eq:free} permits. Also $u-v\ne0$, so we may exchange the
two chosen edges to make $x+u-v$ absent.

Assign $x$ to the shift $j$ at the neighbouring row $y=x+u$.
Three properties will be useful.
\begin{enumerate}
\item The sole arrow out of $j$ at $y$ is $j\to i$, since
$y+j=x+i$ occurs exactly twice. In particular $x=y+j-i$ is
recovered.
\item No other arrow enters $i$ at $y$. For example,
$y+k-i=x+k-j$ is absent since $k\to j$ is absent at $x$.
The same calculation works for $l$.
\item There is no arrow between $k$ and $l$ at $y$, by the two
absences used to choose $u,v$.
\end{enumerate}
If $y$ is full, $k,l$ must therefore both point to $j$. In particular
$y$ is a fork. Every such assignment to $y$ must land at a shift receiving at least two
arrows, so it cannot land at $i$. It cannot land at $k$ or $l$
since their common target $j$ violates item~2. Thus at most one
cycle reaches this fork.

If $y$ has a unique sum, assign the cycle directly to the one
chosen by $y$ for itself. Its shift emits no arrow, leaving at most
three possible receiving shifts. Each receives at most one cycle by
item~1. We refine this count in \sref{sec:bill}.

In Table~\ref{tab:cycle} the second occurrences of the sums in
row $0$ give $0\to1\to4\to16\to0$. Take $u=-1$ and $v=-12$.
Neither $-13$ nor $11$ is a row. At $y=-1$ the only arrow is
$1\to0$, so the unique sum $-1$ can pay for rows $-1$ and $0$.

\begin{table}[!ht]
\caption{A cycle row in $\Z$. Underlines track the four sums from row $0$.}
\label{tab:cycle}
\centering\small
\smallskip
\begin{tabular}{r|rrrr}
$x$ & $x+0$ & $x+1$ & $x+4$ & $x+16$\\ \hline
$0$ & $0$ & $1$ & $4$ & $16$\\
$-1$ & $-1$ & $\underline{0}$ & $3$ & $15$\\
$-3$ & $-3$ & $-2$ & $\underline{1}$ & $13$\\
$-12$ & $-12$ & $-11$ & $-8$ & $\underline{4}$\\
$16$ & $\underline{16}$ & $17$ & $20$ & $32$
\end{tabular}
\end{table}

\newpage
\subsection{Forks}\label{sec:fork}
Choose arrows $j\to i$, $k\to i$ at a fork. Translate the fourth
shift $d$ to zero and independently the fork row to $i$.
These translations relabel the sums. The arrows give
\[
 T=\{0,i,j,k\},\qquad i,j,k\in S .
\]
For $s\in\{i,j,k\}$ a second occurrence of $2s=s+s$ can use only
shift $0$. A different shift $v$ among $i,j,k$ would require the row
$2s-v$, contradicting \eqref{eq:free} at $s$. Since the fork is full, $2i$ is a row. Thus
$0$ is absent by \eqref{eq:free} at $i$.

For a unique sum $r+s$ in row $r$, the other three shifts $p\ne s$
serve as \emph{slots} for charges. A fork with its possible cycle
charges at most two units. First inspect $2j,2k$.

\paragraph{Case A.}
If $2j$ or $2k$ is unique, choose one such $2s$ and charge it at slot $p=i$.
The arrow $i\to s$ in row $s$ recovers the fork row.

\paragraph{A triple sum.}
Otherwise $2j,2k$ are also rows. The sum $i=i+0$ occurs at least
twice and cannot occur at shift $i$, so at least one of $i-j,i-k$
is present. If both are present, charge
the triple $i=i+0=(i-j)+j=(i-k)+k$. Its missing shift $i$
determines the shift receiving the two arrows. In general, if a
fork at $x$ charges a triple $x+d$ with missing shift $t$, the row $x+t-d$
must be present. Indeed $x+t$ has a second occurrence at shift $d$,
by the argument for $2i$ above with the translations undone.

Neither of the other rows can charge this triple. For $p\in\{j,k\}$,
the assignment from $i-p$ at shift $p$ requires $(i-p)+i-p=2i-2p$.
But $2p$ is a row, and $2p\ne i$ by \eqref{eq:free} on $0,p,i$
in $T$. Thus $2i-2p$ is absent by \eqref{eq:free} at $i$ in $S$.
A triple therefore pays at most two units.

\paragraph{Cases B and D.}
Suppose $i-j$ is present and $i-k$ absent, exchanging $j,k$ if
necessary. Put $w=2i-j-k$. List the candidates before testing row membership.
\[
\begin{array}{c|cc}
 \text{sum} &\text{row at shift }i&\text{other possible row and shift}\\ \hline
 2i-j & i-j & w\text{ at }k\\
 2i-k & i-k & w\text{ at }j
\end{array}
\]
For $p=j,k$, the rows $2i-p$ and $2i-2p$ are excluded by
$i,p$ and $i,2p$, respectively. As above $2p\ne i$.
\begin{itemize}
\item[B.] If $w$ is absent, charge the unique sum $2i-j$ with row
$i-j$, shift $i$ and slot $j$. The only arrow out of $j$ there points
to $0$, since the sum $i$ is double.
\item[D.] If $w$ is present, charge the unique sum $2i-k$ with row
$w$, shift $j$ and slot $k$. The only arrow out of $k$ there points
to $i$, since $2i-j$ is double.
\end{itemize}

\paragraph{Recovering the row.}
Fix a unique sum $r+s$ and a slot $p\ne s$. These data can pay for
at most one fork. In A, the arrow $p\to s$ recovers the row $r+p-s$.
In B and D the sole arrow from $p$ has target $q\ne s$. Let
$t$ be the fourth shift besides $p,q,s$, and put $y=r+p-q$.
The following test distinguishes the two cases, independently of
translations.
\[
\begin{array}{c|cc}
 & y+s-q & \text{fork row}\\ \hline
 \mathrm B & \text{present} & y\\
 \mathrm D & \text{absent} & y+s-t
\end{array}
\]
In the coordinates with $d=0$ and fork row $i$, B has
$(r,s,p,q,t)=(i-j,i,j,0,k)$ and D has
$(r,s,p,q,t)=(w,j,k,i,0)$. Thus the tested row is $2i$ in B,
but $0$ in D. This distinction is needed even to identify the
charged row, as the next example shows.

\begin{example}\label{ex:slot}
In $\Z$ take $T=\{0,1,4,16\}$ and
$S=\{-18,-3,1,2,4,8,16,32\}$. Both satisfy \eqref{eq:free}.
The four entries of row $1$ are $1,2,5,17$. Other rows
giving them are $-3,2,4,16$, respectively. Thus the row is full,
and shifts $4,16$ both point to $1$. Here $i=1$, $j=4$,
$k=16$. The row $i-j=-3$ is present, $i-k=-15$ is absent and
$w=-18$ is present. Case D charges $-14=-18+4$ at slot $16$.
The arrow $16\to1$ leads to $y=-3$, and the tested row
$y+s-q=-3+4-1=0$ is absent. Adding $s-t=4-0$ to $y$ recovers the
fork row $1$.
\end{example}

\subsection{How many assignments can meet at a unique sum?}\label{sec:bill}
Translate the paying row $r$ and the shift $s$ of its unique
sum separately to zero. Write $a,b,c$ for the remaining shifts in some order.
No arrow leaves $0$ because its sum is unique.

In a midpoint test a step must be nonzero. Two sums of two shifts
can agree only for the same unordered pair, allowing repetitions.
Otherwise a difference repeats or \eqref{eq:free} fails. Complete a
pair with shift $0$ if needed. This checks the steps below even
when the endpoints coincide.

In Table~\ref{tab:slots} the first subscript is the slot. In
$\mathrm A_{ab}$ the other incoming shift is $b$. In
$\mathrm B_{ab},\mathrm D_{ab}$ the sole arrow from $a$ goes to $b$.
\begin{table}[ht]
\caption{Rows required and excluded for a charge at slot $a$.
The paying row is now $0$. The fork row is included in the required list.}
\label{tab:slots}
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{c|c|l|l}
Type & Fork row & Required rows & Excluded rows\\ \hline
$\mathrm A_{ab}$ & $a$ & $a,\ b,\ 2a-c$ & $c$\\ \hline
$\mathrm B_{ab}$ & $a-b$ & $a-b,\ 2a-b,\ 3a-2b,$ & $a,\ a-c$\\
& & $a-2b,\ a-b+c$ &\\ \hline
$\mathrm D_{ab}$ & $a-b-c$ & $a-b,\ a-b-c,\ 2a-2b-c,$
& $a,\ a-c,\ a-2b$\\
& & $3a-2b-2c,\ a-2c$ &
\end{tabular}
\end{table}

For A with $s=j$, the shifts $(i,j,k,d)$ become $(a,0,b,c)$.
The known row $2i$ becomes $2a-c$ and the absent $0$ becomes $c$.
For B and D first translate only the shifts. In B they become
$(0,a,c,b)$ and the paying row is $i-j=-a$. In D they become
$(b,0,a,c)$ and the paying row is $2i-j-k=2b-a$. After translating
that row to zero, the sole arrow $a\to b$ excludes $a$ and $a-c$.

In Example~\ref{ex:slot} we add $18$ to the rows and subtract $4$
from the shifts. This gives $(a,b,c)=(12,-3,-4)$. The D row of
Table~\ref{tab:slots} requires $15,19,34,50,20$, all present, and
excludes $12,16,18$, all absent. The translated fork row is
$a-b-c=19$.

A direct cycle assignment at slot $p$ requires a sole outgoing
arrow $p\to q$, no other arrow entering $q$, and no arrow between
the remaining shifts. If $f$ forks charge this sum, we claim that
at most $4-2f$ cycles charge it directly.

\paragraph{Type A.}
Under $\mathrm A_{ab}$, the arrows $a\to0,b\to0$ block direct cycles
at $a,b$. At $c$ there is no arrow to $0$, and an arrow to $a$ or $b$
leaves one between the other two shifts. The only other possible A is
$\mathrm A_{ba}$. Neither $a$ nor $b$ can pay for B or D, since both
point to $0$. Table~\ref{tab:slots} rules out B and D at $c$.
\begin{itemize}
\item $\mathrm B_{ca}$ and $\mathrm D_{cb}$ require $c-2a$,
opposite $2a-c$ across zero.
\item $\mathrm B_{cb}$ makes $a-b+c$ the midpoint of $2a-c$ and
$3c-2b$.
\item $\mathrm D_{ca}$ makes $c-a$ the midpoint of $b$ and
$2c-2a-b$.
\end{itemize}
Thus $f\le2$ and there is no direct cycle in this case.

\newpage
\paragraph{Which B and D charges can coexist?}
In both $\mathrm B_{ab}$ and $\mathrm D_{ab}$ the sole arrow from
$a$ goes to $b$. The row $a-2b$ is required in B and excluded in D
(Table~\ref{tab:slots}). With no A charge, two assigned slots are
distinct and their arrows cannot be opposite. On three nonzero
shifts the arrows share a target or form a path.
\begin{itemize}
\item Two B charges are impossible. In $\mathrm B_{ab},\mathrm B_{cb}$
the row $a-b+c$ is the midpoint of $2a-b$ and $2c-b$. In
$\mathrm B_{ab},\mathrm B_{bc}$ the row $a+b-c$ is the midpoint of
$2a-b$ and $3b-2c$.
\item Two D charges must share a target. In
$\mathrm D_{ab},\mathrm D_{bc}$ the row $a-2c$ is the midpoint of
$3a-2b-2c$ and $2b-2c-a$. This step $2a-2b$ is nonzero by
\eqref{eq:free} on the shifts.
\item $\mathrm B_{ab}$ can accompany only $\mathrm D_{ca}$.
Indeed $\mathrm D_{bc}$ requires $b-c-a$, opposite $a-b+c$ across
zero. With $\mathrm D_{cb}$ the row $c-b$ is the midpoint of
$c-b-a$ and $a-b+c$.
\end{itemize}
These checks cover all orders after relabelling. They give $f\le2$.

\paragraph{Direct cycles in the remaining slots.}
At a direct cycle slot $p$ with arrow $p\to q$, the cycle at row
$p-q$ is $q\to p\to u\to v\to q$ for one order $u,v$ of the
remaining shifts. It requires the rows
\begin{equation}\label{eq:cyc}
 2p-q-u,\qquad p-q+u-v,\qquad p-2q+v .
\end{equation}
The charge $\mathrm B_{ab}$ blocks a direct cycle at $a$, since
the corresponding row $a-b$ is a fork. The charge $\mathrm D_{ab}$
blocks a direct cycle at $c$. In fact $c\to0$ would leave the
complementary arrow $a\to b$, and $c\to b$ would share its target.
For $c\to a$ the two orders in \eqref{eq:cyc} require respectively
$2c-a$ or $c-a+b$, opposite the required $a-2c$ or $a-b-c$ across
zero. Also under $\mathrm D_{ab}$ a direct cycle at $a$ would
have to be $b\to a\to0\to c\to b$, since the other order requires
the forbidden $a-2b$.

Thus a single fork charge leaves at most two direct cycles.
With two fork charges none can remain, as the two possible patterns
show.
\begin{itemize}
\item For $\mathrm D_{ab},\mathrm D_{cb}$ only $b$ remains.
It would have to point to $0$ since the other arrows point to $b$.
The two orders in \eqref{eq:cyc} require $b+a-c$ or $b+c-a$,
opposite $c-b-a$ or $a-b-c$ across zero.
\item For $\mathrm B_{ab},\mathrm D_{ca}$ only $c$ remains. Its
forced cycle $a\to c\to0\to b\to a$ requires $2c-a$ by
\eqref{eq:cyc}, making $a-b+c$ the midpoint of $2c-a$ and
$3a-2b$. The step $b+c-2a$ is nonzero by \eqref{eq:free}.
\end{itemize}

With $f=0$ there were at most three direct cycles to begin with.
In all cases the unique sum supports at most four units in addition
to its own row. Every triple sum supports at most two units by
\sref{sec:fork}.
\end{proof}

\begin{proof}[Proof of \tref{thm:equal}]
Equation~\eqref{eq:mult} gives the multiplicity assertions, even for $n=0$.
For $n>0$, equality forces a repeated difference by \lref{lem:distinct}.
Section~\ref{sec:rect} then gives both the classification and its converse.
\end{proof}

\newpage
\section{Which rows can be kept?}\label{sec:deletion}
The existence of a greatest equality subset is elementary. For
$U\subseteq S$ put $\delta(U)=|U+T|-2|U|$. By \tref{thm:floor},
$\delta(U)\ge0$ for $|T|\ge3$. Also
\[
 \delta(U\cup V)+\delta(U\cap V)\le\delta(U)+\delta(V)
\]
since $(U\cap V)+T\subseteq(U+T)\cap(V+T)$. Thus the union of two
equality subsets is an equality subset. The empty set gives a
starting point. With four or more shifts we can identify the greatest
subset explicitly.

\paragraph{Preliminary bounds for \tref{thm:stable}.}
For five or more shifts, \tref{thm:floor} gives $n\le7\Delta$.
For four shifts outside \eqref{eq:plane}, Lemmas~\ref{lem:rectgap}
and~\ref{lem:distinct} give $n\le24\Delta$. These bounds apply to
every subset of the rows, so only the empty set can give equality
in either case. We defer the improvement from $24$ to $20$ to
\sref{sec:unique}.

Suppose then that $T=t+Q$ as in \eqref{eq:plane}. For each occupied
coset $X$ of $H$ put $S_X=S\cap X$. Then
\[
  2|S_X|\le |S_X+T|\le9,\qquad \Delta=\sum_X\delta(S_X).
\]
The lower bound follows from \tref{thm:floor} and the identity from
the disjoint output cosets $X+t$. Each piece has at most four rows,
and by \lref{lem:grid} and Figure~\ref{fig:plane} it has zero excess exactly
when it is a cross.

Discard each piece of positive excess. Each discarded piece costs
at most four rows and contributes at least one unit of excess, so
the number discarded is at most $4\Delta$. Every equality subset
has zero excess separately in each coset it meets. There it needs
a whole cross of four rows, so it cannot use a discarded piece.
The retained set is therefore the greatest equality subset $R$.
It is the union of all crosses contained in $S$.

In particular $24\Delta<n$ already forces a square and
$|R|\ge n-4\Delta>0$. To see that the loss is sharp, take
$G=\F_3^2\times\Z$, with $T=Q$ at height zero. For an integer $r\ge0$ take
the first $r+1$ powers of three, starting at one. Put $C$ at the
first $r$ heights and $Q$ at the last, $3^r$. Each successive height
exceeds twice every earlier one, so the heights are progression-free.
The union therefore satisfies \eqref{eq:free}. Each cross contributes eight sums,
whereas $Q+Q=\F_3^2$ gives nine at the last height. Hence
\[
 n=4r+4,\qquad B=8r+9,\qquad\Delta=1,\qquad |R|=4r .
\]
All four rows of the last piece must go. For $r=5$ this gives
$24$ rows and $49$ sums. Here $24\Delta=n$ but $20\Delta<n$.
Increasing $r$ makes $\Delta/n$ arbitrarily small with the same
shifts and the same loss of four rows.

\begin{example}[Why the quotient concerns the retained rows]\label{ex:73}
Use the same $G$ and $T$. Put $C$ at height zero, the single point
$(0,0)$ at height one, and $D=\{1,2\}^2$ at height two. Add one
copy of $C$ at each of the sixteen heights $5\cdot3^i$ for
$0\le i<16$. The only nonconstant progression of heights, up to
reversal, is $0,1,2$. It cannot lift to a progression of rows since
$C\cap(-D)=\varnothing$. Within each height \eqref{eq:free} holds,
as $D$ is a translate of $Q$.
The seventeen crosses give $17\cdot8$ sums. The singleton gives four
and $D$ gives nine, so
\[
 n=73,\qquad B=149,\qquad 24\Delta=72<73 .
\]
The image of $S$ in the quotient still contains $0,1,2$.
Deleting the two pieces at heights one and two leaves exactly the
$68$ rows of $R$.
\end{example}

\newpage
\section{Recognising the surviving rows}\label{sec:unique}
One can recover $R$ without finding the crosses. For a square, decide
which rows to keep from the original multiplicities alone. With four
shifts, few unique sums already force a square.

\begin{proposition}[Unique sums]\label{cor:unique}
Suppose $|T|=4$ and let $m_1$ count the unique sums.
\begin{enumerate}
\item If $T$ is not a square as in \eqref{eq:plane}, then $n\le5m_1$.
\item If $T$ is a square, $R$ consists precisely of the rows having
no unique sum in the original array. Thus $|S\setminus R|\le m_1$.
\end{enumerate}
In particular, $5m_1<n$ forces a square and a nonempty $R$. This holds
whenever $20\Delta<n$. Even in this range the coefficient one in the
deletion bound is best possible.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{cor:unique}]
First suppose $T$ is a square. Choose an origin in each occupied coset of $H$. Its grid
contains at most four points of $S$. A sum tests a translate of $-Q$.
These translates
are precisely the boxes obtained by choosing two horizontal and two
vertical lines. If one horizontal line is empty, take any point $x$ of
$S$ in the grid. Use the empty line and the horizontal through $x$.
On the latter,
one of the two other cells is empty by \eqref{eq:free}. Taking the
verticals through $x$ and that cell gives a box containing just $x$.
This produces a unique sum in its row. The vertical case is identical.

If every horizontal and vertical line is occupied, there are at least
three points. With exactly three, their sum would be zero, giving a
progression. With four points, exactly one
horizontal and one vertical contain two points each. Their intersection
is empty. Otherwise translate it to the origin. The other points must be
$(u,0),(0,v),(-u,-v)$, again in progression. We therefore have a cross.
Each of its sums occurs twice by Figure~\ref{fig:plane}. Different
cosets have disjoint sums. Thus the rows with no unique sum form
precisely the union of whole crosses identified in \sref{sec:deletion}.
Each discarded row accounts for a different unique sum, proving part~2.

\paragraph{Other parallelograms.}
Refine the proof of \lref{lem:rectgap}. On short axes the subgroup
has size at most sixteen. On each occupied coset $X$ the excess
$\delta(S_X)$ is positive. Thus $2|S_X|+1\le |S_X+T|\le16$,
so there are at most seven rows and, by \eqref{eq:mult}, at least
two unique sums in each piece. On a long axis, a run of ones in $h$ has two
ends. Each adjacent site outside the run is an empty or a full pair.
An empty end contributes one unique sum, a full end one triple sum.
Indeed the two consecutive pairs together count exactly the
representations of one sum. Each sum of odd multiplicity occurs at
just one such transition. Even if both ends meet the same outside
site, the transitions are distinct.

A run has length at most eight. Suppose it starts just after a full
site at index $0$, where both colours are available. If it reaches $4$,
the colours at $1,2,4$ must alternate, say $0,1,0$, by the triples
$0,1,2$ and $0,2,4$. If it reaches $7$, that site has colour $1$ and
$3,6$ have opposite colours. If $3$ has colour $0$, the indices $1,3,5$
force $5$ to have colour $1$, contradicting $5,6,7$. Otherwise $4,5,6$
force the same choice at $5$, contradicting $3,5,7$.

With two full ends, a run of length six is impossible since $1,4$
have the same colour and $7$ has both. At length five, $0,3,6$ give
a progression even if the ends coincide, since $3a\ne0$.

The length limits $8,6,4$ for zero, one or two full ends allow four
sites per empty end and two per full end. Hence
\[
 n\le |\operatorname{supp}h|\le4m_1+2m_3\le5m_1 ,
\]
since \eqref{eq:mult} gives $m_3\le m_1-2\Delta\le m_1/2$.

\paragraph{Twelve distinct differences.}
In \sref{sec:charges} some forks charge a triple sum. We match each
charged triple to a different unique sum carrying at most three units.
Moving the triple's charge there gives a bound of five per unique sum.

For the triple $i$ in \sref{sec:fork} we have
$i,j,k,2i,2j,2k,i-j,i-k\in S$ and $0\notin S$. Fix an ordering of
$j,k$ for which $i-j+k$ is absent, possible since it and $i-k+j$
are opposite across $i$. Put $y=i-j$ and $w=2i-j-k$. At $y$ we have
\begin{itemize}
\item $j$ points to $0,k$ only, since $y+j=i$, $y+j-k=i-k\in S$
and $0\notin S$. It receives no arrow, as $y+i-j=2i-2j\notin S$
by \sref{sec:fork} and opposite arrows are impossible.
\item $i$ can point only to $k$, and does so exactly when $w$ is
present. The row $2i-j$ is excluded by $i,j$.
\item $k$ can point only to $i$, since $y+k\notin S$ and $j\to k$.
\end{itemize}
For each charged triple use the unique sum $y+s$ with $s=i$ if $w$ is absent and $s=k$
otherwise. Its representation recovers $y$. Only $j$ has two outgoing
arrows and none incoming, since $0,k$ receive arrows and $i$ emits
at most one. Thus $y+j$ recovers the triple in any coordinates.
This proves injectivity for any such choices of ordering.

No direct cycle reaches $y$. Its arrow $p\to q$ at $y$ would be
the only arrow leaving $p$ and the only one entering $q$, with no
arrow between the two remaining shifts (\sref{sec:cycle}). The shift $j$ can be neither source nor target.
As a remaining shift it could point only to the source, also impossible.

At most one fork charges $y+s$. A B or D charge needs a sole
arrow to a shift other than $s$, possible only at slot $0$.
Neither can coexist with A by \sref{sec:bill}. For A exactly two
shifts point to $s$, by Table~\ref{tab:slots}.
\begin{itemize}
\item If $s=i$, these must be $0,k$. An A charge at slot $0$
would require $k-j$ and $-2j$ as rows. The first comes from
$k\to i$, the second from translating $2a-c$ in Table~\ref{tab:slots}
back to $y+2\cdot0-i-j$. But $k-j$ is the midpoint of $-2j,2k$,
and $k\ne-j$. Only slot $k$ remains.
\item If $s=k$, the two shifts are $j,i$. An A charge at slot $i$
would require a full fork at $y+i-k=w$. There $j,k$ point to $i$.
The rows $w-j=2(i-j)-k$ and $w-k=2(i-k)-j$ are forbidden by
\eqref{eq:free}, since $i\ne j+k$ by distinct differences. This rules
out $0\to j$ and $0\to k$. Fullness would thus require both
$i\to0$ and $0\to i$. Only slot $j$ remains.
\end{itemize}
The unique sum consequently pays at most one unit for its row and
two for a fork with its possible cycle. This proves part~1.

\paragraph{Threshold and sharpness.}
If $5m_1<n$, part~1 forces a square and part~2 leaves at least
$n-m_1>0$ rows. It suffices that $20\Delta<n$, since $m_1\le4\Delta$.
Neither strict test holds for $S=\varnothing$. In the family of
\sref{sec:deletion} the only unique sums are the four corners of
$Q+Q$ at the last height. Already at $r=5$ we have $5m_1=20<24=n$
and all four rows at that height must go.
\end{proof}

\begin{proof}[Proof of \tref{thm:stable}]
Section~\ref{sec:deletion} gives the greatest set $R$, its description
and the sharp deletion bound. Outside the square, four shifts give
$n\le5m_1\le20\Delta$ by Proposition~\ref{cor:unique} and \eqref{eq:mult}.
Five or more give $n\le7\Delta$ by \tref{thm:floor}. Thus $20\Delta<n$
forces a square and $|R|\ge n-4\Delta>0$.
\end{proof}

\newpage
\begin{example}[Moving a two-unit charge]\label{ex:transfer}
In $\Z$ let $T=\{0,1,10,100\}$ and
\[
 S=\{-108,-99,-88,-9,-7,1,2,10,20,100,102,200\}.
\]
Both sets satisfy \eqref{eq:free}. At row $2$ the cycle is
$0\to1\to10\to100\to0$. With $u=-1$ and $v=-90$ the two excluded
rows in \sref{sec:cycle} are $-89,91$, so the cycle can pass its unit
to row $1$. There $10,100$ point to $1$, and $20,200$ are rows.
The fork and its cycle thus charge the triple
$1=1+0=-9+10=-99+100$. Taking $j=10$ gives $y=-9$ and $w=-108$.
The rows $-9,-99$ both occur, but neither can charge this triple.
They would need the absent rows $-18,-198$, respectively.
We move both units to $91=-9+100$. This sum is unique because
the other possible rows $91,90,81$ are absent.
\end{example}

\subsection{Recovery in one round}
For $|T|\ge4$ the following two steps return the greatest equality subset.
\begin{enumerate}
\item Test whether $T$ is a square. Try $t,u,v\in T$, set $a=u-t$,
$b=v-t$ and check $a,b\ne0$, $a\ne\pm b$, $3a=3b=0$ and
$T=\{t,u,v,t+a+b\}$.
If no choice works, return $\varnothing$.
\item Otherwise count each sum $x+t$ over $S\times T$. Mark every row
containing a sum of multiplicity one. Delete the marked rows
simultaneously and return the remaining rows.
\end{enumerate}
If $T$ is a square, any vertex and its two neighbours pass the first
test. Proposition~\ref{cor:unique} then gives the result in one round.
Otherwise \tref{thm:stable} gives $R=\varnothing$.

\paragraph{Two ways to detect a square.}
Take $T=Q$ at height zero in $\F_3^2\times\Z$.
In Table~\ref{tab:tests} five crosses at heights $1,3,9,27,81$ give
forty double sums. At height $243$, $Q$ gives the nine sums of $Q+Q$ and a
point gives four. Either way four sums are unique. The first line
passes both tests, the second only $5m_1<n$.
\begin{table}[ht]
\centering
\caption{The two strict tests for the same twenty surviving rows.}
\label{tab:tests}
\begin{tabular}{lrrrrrrr}
Rows at height $243$ & $n$ & $B$ & $m_1$ & $\Delta$ & $5m_1$ & $20\Delta$ & $|R|$\\ \hline
$Q$ & 24 & 49 & 4 & 1 & 20 & 20 & 20\\
$\{(0,0)\}$ & 21 & 44 & 4 & 2 & 20 & 40 & 20
\end{tabular}
\end{table}

\paragraph{Why test the shifts first?}
Join each row to its sums.
In the terminology of Di et al.~\cite[Definition~1.1 and Lemma~1.1]{dptru},
a \emph{stopping set} consists of rows giving every adjacent sum at
least two neighbours in the set. Their iterative rule deletes rows
incident to a current sum of degree one. No stopping set can lose its
first row this way. The final rows form a stopping set, hence the
greatest one. For four shifts \eqref{eq:mult} identifies stopping
sets with equality subsets.

A single round without the square test can fail even in $\Z$. Take
\[
 S=\{-90,-9,-1,0,100\},\qquad T=\{0,1,10,100\}.
\]
Both satisfy \eqref{eq:free}. The only sums that repeat are the four entries of row $0$.
\[
 0=-1+1,\quad 1=-9+10,\quad 10=-90+100,\quad 100=100+0 .
\]
Only row $0$ survives the first round. It disappears in the second.
The square test rejects $T$ at once.

For more shifts take $S=C\times C$, $T=Q\times Q$ in $H\times H$.
Both satisfy \eqref{eq:free}. Each sum occurs four times by
Figure~\ref{fig:plane}. All rows survive iteration,
yet $B=64$ and $2n=32$.

\section*{Concluding remarks}
With four shifts outside the square we obtain
$n\le5m_1\le20\Delta$. We do not know the best coefficient in either
$n\le20\Delta$ here or $n\le7\Delta$ for five shifts. Over the integers
the square cannot occur. The inequality $4B\ge9n$ for four shifts remains
undecided by this argument.

\section*{Verification}
Start in \path{problems/038-four-prescribed-translates/}. The file
\texttt{Statement.lean} lists the claims verified in Lean~4.36.0 with
Mathlib. Look for each module below in \path{formal/} with suffix
\texttt{.lean}. The proofs require no search over groups or sets.

\paragraph{\tref{thm:floor} and \lref{lem:three}.}
In \texttt{AbelianClaims}, apply \verb|sum_bound| and
\verb|two_representatives| to any three shifts.
For $|T|\ge5$, \verb|five_shifts| in \texttt{JointGap} gives $n\le7\Delta$.
For three shifts, \verb|connected_excess| and \verb|tree_count| in
\texttt{AbelianClaims} give the excess per component and count those
that peel. A family peels if every nonempty subfamily has a row
sharing at most one sum within it. The cycle interpretation is a
separate graph argument. A cycle prevents peeling on its rows.
Conversely, deleting private sums from a violating subfamily leaves
minimum degree at least two, hence a cycle. The spanning-tree count
in \lref{lem:three} gives just one cycle in that component.

\paragraph{\tref{thm:equal}.}
For four shifts, \verb|no_singletons| in \texttt{RecMain} includes empty
$S$ (see also \verb|empty_board| in \texttt{RecBoundary}).
In \texttt{FourEquality}, \verb|pair_count| gives two representations
per sum at equality and \verb|physical_equality| classifies nonempty $S$.
The Lean proof uses arrows directly,
without the quantitative bound of \lref{lem:distinct}.
The quotient condition is \verb|actual_quotient| in \texttt{FourQuotient},
and centre choices are covered by \verb|choose_centers| in \texttt{FourFibres}.

\paragraph{\tref{thm:stable} and Proposition~\ref{cor:unique}.}
Off a square, \texttt{JointGap} gives the preliminary $n\le24\Delta$
(\verb|gap|) and rules out nonempty equality subsets (\verb|only_empty|).
In \texttt{JointStability},
\verb|greatest| and \verb|on_plane| give $R$ and the $4\Delta$ bound.
For four nonsquare shifts,
\verb|outside| and \verb|singleton_bound| in \texttt{RecMain} give
$n\le5m_1\le20\Delta$. On a square, \verb|square_pass|
gives one-round recovery and the $m_1$ bound.
In the same module the strict tests
are \verb|trigger| for $5m_1<n$ with four shifts and
\verb|excess_trigger| for $20\Delta<n$ with at least four.
In \texttt{RecRecover}, \verb|test_correct| and \verb|recovery| verify the algorithm.

\paragraph{Examples.}
In \texttt{RecSharp}, \verb|exact_family| and \verb|twenty_four|
prove both deletion bounds sharp (Table~\ref{tab:tests}, first row).
\texttt{AbelianWitness} checks $\F_2^2$ and $\Z/8\Z$
(\verb|weak_fails|, \verb|cyclic_equality|).
For the short axis, \verb|four| in \texttt{PlaneCases} translates $T$ by $(1,2)$.
In \texttt{RecBoundary},
\verb|filter_alone| adds $2$ to the integer rows, so the unguarded filter
leaves just $2$. Table~\ref{tab:cycle},
the second row of Table~\ref{tab:tests}, the product and
Examples~\ref{ex:slot}, \ref{ex:73} and~\ref{ex:transfer} are worked checks in the text.

\paragraph{Reproduction.}
Run the recovery examples in the problem directory with Python 3.9 or later.
\par\smallskip\noindent\verb|python3 checks/four.py|
\par\smallskip\noindent Prepare the pinned dependencies as in \verb|formal/README.md|.
In \verb|formal/| use unoptimised Python 3.10 or later. The output path must not yet exist.
\par\smallskip\noindent\verb|python3 -I -B -X utf8 replay.py --output ../proof-run|
\par\smallskip\noindent A successful run writes \verb|verified.json| last.
The complete sources accompany this edition.
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/four-prescribed-translates-v1.0.0}
\par\smallskip\noindent{\footnotesize\ttfamily\href{\releaseurl}{\releaseurl}\par}

For~\cite{ordered}, use tag \texttt{sparse-critical-sumsets-v2.0.6} in the same repository.

\clearpage
\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards.
OpenAI Codex developed the proofs, formalized them in Lean, wrote and
ran the checks and drafted the paper.
Gemini Neon reviewed an earlier version for mathematics and presentation.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}